\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath, amssymb, amsthm}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem*{conjecture}{Conjecture 6.3}
\theoremstyle{remark}

\title{GRANULARITY OF CYCLE GRAPH LIE ALGEBRAS}
\author{JIAQI LYU \\ \small Independent researcher, Malaysia}
\date{25 December 2026}

\begin{document}

\maketitle

\begin{abstract}
Hanlon, Moon and Park conjectured that the graph Lie algebra of every cycle is granular: each fixed-weight summand of its Chevalley--Eilenberg homology is concentrated in at most one degree. We prove this conjecture by identifying the summands with signed complexes of edge selections. A local subdivision of a vertex of weight two induces a quasi-isomorphism, reducing the case of weights one and two to the independence complex of a longer cycle. Forced coordinates reduce to path complexes. The argument works integrally and gives explicit homology ranks and degrees for every weight whose coordinates are one or two.
\end{abstract}


\section{Introduction}

Let $G$ be a finite simple graph. Its graph Lie algebra $\mathfrak{g}_G$ over $\mathbb{Z}$ is free as a $\mathbb{Z}$-module on generators $x_v$ for $v \in V(G)$ and $y_e$ for $e \in E(G)$. Choose an orientation of each edge; if $e$ is oriented from $u$ to $v$, put $[x_u, x_v] = y_e$. All brackets between nonadjacent vertices and all brackets involving edge generators are zero. Changing an orientation amounts to changing the sign of a generator. Over a field this is the usual graph Lie algebra associated with the construction of Dani and Mainkar \cite{mainkar}; see also the cohomological study \cite{aldi}.

The weight of $x_v$ is the $v$th coordinate vector, and the weight of $y_{\{u,v\}}$ is the sum of the $u$th and $v$th coordinate vectors. This gives a decomposition of the Chevalley--Eilenberg chain complex, since its differential preserves weight. Write $H_p^\mu(G; R)$ for the weight-$\mu$ summand over a coefficient ring $R$. Following Hanlon, Moon and Park \cite{hanlon}, a graph is granular over a field if, for every weight $\mu$, at most one group $H_p^\mu$ is nonzero. In particular, an acyclic weight summand presents no obstruction.

Hanlon, Moon and Park prove granularity for spider graphs, including paths \cite[Theorem 3.2]{hanlon}, and pose the following conjecture after checking cycles with up to eight vertices:

\begin{conjecture}
Cycles are granular.
\end{conjecture}

We prove a slightly stronger result.

\begin{theorem}\label{thm:main}
Let $C_n$ be the simple cycle on $n \ge 3$ vertices. For every weight $\mu$ the groups $H_p^\mu(C_n; \mathbb{Z})$ are free abelian and vanish outside at most one degree. Consequently $C_n$ is granular over every field.

If $\mu \in \{1, 2\}^n$ and $W = \sum_i \mu_i$, the unique nonzero homology group has the rank and degree displayed below:
\begin{center}
\begin{tabular}{ccc}
\toprule
$W$ & $p$ & $\operatorname{rank}_{\mathbb{Z}} H_p^\mu(C_n; \mathbb{Z})$ \\
\midrule
$3k$ & $2k$ & $2$ \\
$3k+1$ & $2k+1$ & $1$ \\
$3k+2$ & $2k+1$ & $1$ \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

The main observation is that a vertex of weight two may be replaced by two vertices of weight one without changing the fixed-weight homology. The additional edge produces a contractible quotient complex. This allows a uniform simplicial model even when the original weight imposes both upper and lower bounds on incident edges. The connection between weight summands of free two-step Lie algebras and bounded-degree graph complexes is classical; see Jonsson \cite[\S 1]{jonsson}. Our argument concerns paths and cycles rather than complete graphs.

\section{The signed edge-selection complex}

For a fixed weight $\mu$, a basis element of the Chevalley--Eilenberg complex is indexed by a pair of subsets $(U, E)$ of vertices and edges. It is represented by the wedge of the selected edge generators followed by the selected vertex generators, in fixed orders. Let $u_i$ indicate membership in $U$ and let $e_a$ indicate membership of an edge $a$ in $E$. Then
\[
\mu_i = u_i + \sum_{a \ni i} e_a.
\]
Thus a choice of $E$ uniquely specifies $U$ if the choice is admissible, meaning
\begin{equation}\label{eq:admissible}
\mu_i - \sum_{a \ni i} e_a \in \{0, 1\} \qquad (i \in V(G)).
\end{equation}
A weight having no admissible choice gives the zero complex. For every admissible choice, put $W = \sum_i \mu_i$ and $j = |E|$. The original chain degree is
\begin{equation}\label{eq:degree}
p = |U| + |E| = W - j.
\end{equation}
We use the reindexed cochain degree $j$ and write $\mathcal{C}_\mu^j(G)$ for the resulting complex.

\begin{lemma}\label{lem:signed-complex}
If $G$ is a path or cycle, then the reindexed weight complex is isomorphic to the free complex with basis the admissible edge sets and differential
\begin{equation}\label{eq:diff}
d[E] = \sum_{\substack{a \notin E \\ E \cup \{a\} \text{ admissible}}} (-1)^{|\{b \in E : b < a\}|} [E \cup \{a\}].
\end{equation}
Here $<$ is any fixed total order on the edges.
\end{lemma}

\begin{proof}
A nonzero differential term removes two selected vertices and inserts their previously unselected edge. For an absent edge $a = \{u, v\}$, condition \eqref{eq:admissible} permits its addition precisely when both endpoint vertices are selected: adding it lowers the two vertex indicators by one. Hence the allowable terms are exactly those in \eqref{eq:diff}.

Order the vertices successively along the path or cycle, and take all edge generators first in the exterior basis. Orient each edge from its smaller to its larger endpoint. In the usual Chevalley--Eilenberg convention,
\[
\partial(z_1 \wedge \cdots \wedge z_p) = \sum_{r < s} (-1)^{r+s+1} [z_r, z_s] \wedge z_1 \wedge \cdots \widehat{z_r} \cdots \widehat{z_s} \cdots \wedge z_p.
\]
In a nonzero term, modulo two, $r+s+1$ equals the number of selected vertices strictly between the endpoints. Inserting the bracket in its ordered edge position produces exactly the edge-order sign in \eqref{eq:diff}. For consecutive vertices there are no intervening vertices. For the cyclic seam, whose endpoints are the first and last vertices, there are $|U| - 2 = W - 2j - 2$ intervening selected vertices. Its parity depends only on the fixed weight. Therefore for each edge $a$ the additional sign is a constant $\epsilon_a \in \{1, -1\}$ on the weight summand. Rescaling each basis monomial by $\prod_{a \in E} \epsilon_a$ removes these constants. This proves \eqref{eq:diff}, including the seam, over $\mathbb{Z}$.
\end{proof}

For a vertex of valency two, writing $l, r$ for its incident edge bits, condition \eqref{eq:admissible} gives
\begin{center}
\begin{tabular}{cc}
\toprule
$\mu_i$ & condition \\
\midrule
$0$ & $l = r = 0$ \\
$1$ & $l + r \le 1$ \\
$2$ & $l + r \ge 1$ \\
$3$ & $l = r = 1$ \\
\bottomrule
\end{tabular}
\end{center}
A weight outside $\{0, 1, 2, 3\}$ at a valency-two vertex is impossible. At a path endpoint the weights $0$ and $2$ force, respectively, absence and presence of its sole edge; weight $1$ imposes no restriction.

\section{Subdivision of a weight-two vertex}

\begin{lemma}\label{lem:subdivision}
Suppose that $v$ is an internal vertex of a path, or a vertex of a simple cycle, and $\mu_v = 2$. Form $G'$ by replacing $v$ by two consecutive vertices $v', v''$ joined by a new edge $h$, with the former left edge $l$ incident to $v'$ and the former right edge $r$ incident to $v''$. Let $\mu'$ coincide with $\mu$ away from $v$ and set $\mu'_{v'} = \mu'_{v''} = 1$. There is an integral quasi-isomorphism
\[
\mathcal{C}_\mu^\bullet(G) \longrightarrow \mathcal{C}_{\mu'}^\bullet(G')
\]
preserving both the edge-selection degree and the original Chevalley--Eilenberg degree.
\end{lemma}

\begin{proof}
Use Lemma \ref{lem:signed-complex} and place $h$ first in the edge order on $G'$, with the old edge order unchanged. The old restriction was $l + r \ge 1$. The two new restrictions are $l + h \le 1$ and $h + r \le 1$. Thus the map sending an old selection to the same edge selection with $h = 0$ identifies the original complex with the submodule $S$ on the selections satisfying $h = 0$ and $l + r \ge 1$. Indeed, it is a subcomplex: adding old edges cannot destroy $l + r \ge 1$, and adding $h$ is forbidden.

Consider the quotient $Q = \mathcal{C}_{\mu'}^\bullet(G') / S$. Its basis has $l = r = 0$, with either value of $h$; the conditions on other edges are identical in both $h$-sectors. Differential terms adding $l$ or $r$ either land in $S$ (when $h = 0$) or are forbidden (when $h = 1$). Write $A$ for the selections in the $h = 0$ sector of this quotient, with its outside-edge differential $\delta$. Use $hA$ to denote their copies with $h = 1$ shifted up one degree. Since $h$ is ordered first,
\[
da = \delta a + ha, \qquad d(ha) = -h\delta a.
\]
Here $\delta$ is the part of the differential adding an outside edge, and $ha$ denotes the corresponding basis copy, not a new sign convention. Define the degree $-1$ operator $s$ by $s(a) = 0$ and $s(ha) = a$. Then $ds + sd$ is the identity on both sectors. Therefore $Q$ is contractible over $\mathbb{Z}$. The short exact sequence with quotient $Q$ yields the asserted quasi-isomorphism. The map preserves the number of selected edges, and since $\sum_i \mu'_i = \sum_i \mu_i$, equation \eqref{eq:degree} consequently gives preservation of the original degree as well.
\end{proof}

\section{Uniform restrictions and forced coordinates}

Let $K(F)$ denote the augmented simplicial cochain complex of the independence complex $\operatorname{Ind}(F)$ of a finite graph $F$. We index it by the cardinality $j$ of an independent set, so the empty set is in degree zero (the usual reduced cochain degree is $j - 1$). Its differential is signed addition of a vertex of $F$.

\begin{lemma}\label{lem:ind-complex}
For the path $P_m$ on $m \ge 0$ sites, $H^j(K(P_m))$ is free abelian and is given by
\begin{center}
\begin{tabular}{cc}
\toprule
$m$ & nonzero cohomology \\
\midrule
$3k$ & $\mathbb{Z}$ at $j = k$ \\
$3k+1$ & none \\
$3k+2$ & $\mathbb{Z}$ at $j = k+1$ \\
\bottomrule
\end{tabular}
\end{center}
For the cycle $C_N$, $N \ge 3$, the corresponding list is
\begin{center}
\begin{tabular}{cc}
\toprule
$N$ & nonzero cohomology \\
\midrule
$3k$ & $\mathbb{Z}^2$ at $j = k$ \\
$3k+1$ & $\mathbb{Z}$ at $j = k$ \\
$3k+2$ & $\mathbb{Z}$ at $j = k+1$ \\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
These computations also follow from the classical homotopy types of the relevant independence complexes \cite[Proposition 11.17]{kozlov}. For completeness, a direct cochain argument follows. The bases $m = 0, 1, 2$ are immediate: $K(P_0)$ consists only of the empty set, $K(P_1)$ is a two-term isomorphism, and $K(P_2)$ has a rank-two term in degree one with a primitive rank-one coboundary from degree zero.

For $m \ge 3$, the independent sets containing site $2$ span a subcomplex, isomorphic to $K(P_{m-3})$ with all degrees increased by one: sites $1$ and $3$ are absent and site $2$ is fixed. Order the fixed site last to preserve the exterior signs of the other sites. In the quotient, site $2$ is absent and site $1$ is unrestricted. Ordering site $1$ first, the two copies indexed by its absence and presence admit the same contraction as in Lemma \ref{lem:subdivision}. Hence the quotient is acyclic, proving the recurrence and the formula for paths.

For a cycle $C_N$, the subcomplex consisting of independent sets containing a designated site is $K(P_{N-3})$ shifted up one degree, whereas the quotient is $K(P_{N-1})$. The path calculation and the resulting long exact sequence show that when $N = 3k$ both outside cohomologies are $\mathbb{Z}$ in degree $k$, with all other groups zero. The resulting short exact sequence splits since the quotient group is free. When $N = 3k+1$ only the quotient has nonzero cohomology, in degree $k$; when $N = 3k+2$ only the subcomplex has nonzero cohomology, in degree $k+1$. This includes $N = 3$ since $P_0$ is allowed.
\end{proof}

\begin{lemma}\label{lem:paths}
For every finite path $P$, including a one-vertex path, each integral weight summand of its Lie homology is free abelian and concentrated in at most one degree.
\end{lemma}

\begin{proof}
An impossible weight gives zero. An isolated vertex has a unique admissible basis element for weight zero or one. For a larger path, suppose that an endpoint has weight zero or two, or that an interior vertex has weight zero or three. The vertex generator and every incident edge generator are then forced absent (in the zero case) or present (in the maximal weight case). Delete the vertex and its incident edges; when the edges are present subtract one from the weight of each neighboring vertex. Admissible selections of the remaining graph correspond bijectively to the original ones, with fixed factors restored. A negative adjusted weight yields no admissible selection. No nonzero differential term can use a removed edge, since its endpoint vertex is absent or since that edge is already present. Place the fixed present edge generators last in \eqref{eq:diff}; then the differential on the remaining edge selections is unchanged up to a constant degree shift. The remaining graph is one or two paths of strictly smaller size. In the latter case the reindexed complex is the graded tensor product of the two weight complexes, by ordering the two sets of edges in successive blocks. The induction hypothesis and the integral K\"unneth theorem give concentration and freeness for their tensor product.

Otherwise every endpoint has weight one and each interior weight is one or two. Apply Lemma \ref{lem:subdivision} to all weight-two vertices. All vertices now have weight one. The endpoint restrictions are vacuous and the internal restrictions forbid selection of consecutive edges. Thus the signed edge-selection complex is precisely $K(P_m)$, where $m$ is the number of edges in the resulting path. Lemma \ref{lem:ind-complex} completes the proof by induction on the size of the original path, since subdivision in this last step terminates when there are no more weight-two vertices and invokes no induction hypothesis.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Fix $\mu$. If any coordinate is outside $\{0, 1, 2, 3\}$, the weight complex is zero. If a coordinate is zero, delete its vertex and its two absent incident edges; the remaining graph is a path. If a coordinate is three, its vertex and both incident edges are present. Delete them, subtract one from each of the two neighboring weights, and shift the original chain degree down by three. In both cases the same forced-factor argument as in Lemma \ref{lem:paths} identifies the weight complex with a path weight complex up to a constant degree shift. Lemma \ref{lem:paths} applies. This works also for a triangle, whose deletion leaves an ordinary two-vertex path.

It remains that $\mu \in \{1, 2\}^n$. Apply Lemma \ref{lem:subdivision} once for each vertex of weight two. The resulting simple cycle has $W = n + |\{i : \mu_i = 2\}|$ vertices, all of weight one. Its admissible edge sets are independent sets in the cyclic edge-adjacency graph, itself a cycle $C_W$. The associated cochain complex is $K(C_W)$. Its integral cohomology is given by Lemma \ref{lem:ind-complex}. Each subdivision preserves $j$ and $p = W - j$, so this is exactly the rank and degree table in the theorem.

All chain complexes in question are complexes of free abelian groups. Since the integral homology of each weight complex is free, the universal coefficient theorem shows that over any field its homology is given by scalar extension, with no additional torsion terms. In particular the original conjecture over $\mathbb{C}$ holds.
\end{proof}

\section{Remarks}

The proof isolates a local mechanism that works in both path and cycle complexes. In particular, the subdivision preserves individual fixed-weight homology groups, not just their Euler characteristics. Thus the integral concentration statement is independent of a computational cutoff or of numerical rank calculations.

There is also a connection to the periodic Nicolai supersymmetric fermion model \cite{nicolai, sannomiya}. On the exterior algebra of $2n$ anticommuting site generators, the cycle differential replaces a pair of adjacent vertex generators (separated by one edge site) by that edge generator. In exterior creation and annihilation notation it is the corresponding periodic Nicolai supercharge, up to generator orientations. Weight coordinates are the conserved occupation sums on a vertex site and its two incident edge sites. The homology degree records total occupation. Theorem \ref{thm:main} therefore also describes concentration in those joint occupation-sum sectors. The ground-state enumeration of the open-chain Nicolai model has been studied by La, Schoutens and Shadrin \cite{la}; we make no claim here about priority for aggregate ground-state counts.

\subsection*{AI assistance}
OpenAI AI assistants were used to develop and organize the mathematical arguments, examine related literature, perform internal proof checks, and prepare this manuscript.

\end{document}